\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\mass}{\frac{\alpha' m^2}{4}}
\title{Sublattice Weak Gravity Bounds in Abelian Heterotic Orbifolds}
\author{Christopher D. Long}
\date{21 December 2026}
\hypersetup{pdftitle={Sublattice Weak Gravity Bounds in Abelian Heterotic Orbifolds},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
For conventional symmetric six-dimensional toroidal
orbifolds of the heterotic string with Abelian supersymmetric
point group and commuting gauge shifts, we identify an explicit
moduli-independent lattice of charges and bound its one-string
tree-level spectrum. The lattice is the Euclidean dual of the
projection of the parent Narain lattice onto the gauge directions.
A character-distance construction yields a mass bound at every
nonzero site for all seventeen point-group types, strictly below
the usual level-one comparison threshold at every nonzero site
for six types and at all sites of squared norm at least six
for every type. The exceptional root case in the order-36 point
group is handled by a uniform short momentum--winding orbit
on two hexagonal tori. For all nine cyclic types we also give
a strict bound on every gauge charge in each primitive twisted
sector, including charges below the usual left-moving vacuum
offset. In prime orders three and seven this yields an enlarged
uniformly bounded sublattice. An explicit small-radius root
obstruction illustrates why dropping the Wilson-neutrality
condition is not valid in general. The results are spectral,
not a proof of nonperturbative monopole confinement.
\end{abstract}

\section{Introduction and scope}
The sublattice weak gravity conjecture requires sufficiently
light charged particles at every site of a finite-index
sublattice of the electric charge lattice. Heidenreich, Reece
and Rudelius (HRR) developed the tree-level string comparison
and established broad sublattice results for perturbative
heterotic orbifolds \cite[Sec.~3]{hrr}. Reece and Rudelius
\cite{rr} connect lattice weak gravity failure to fractional
monopole confinement, following \cite{etheredge}.
We do not re-claim the general sublattice conjecture as a new
result. Our purpose is to specify a concrete, relatively fine
lattice and explicit oscillator thresholds, independent of
compatible toroidal moduli, including the lowest charges.
This is also a useful input to the magnetic problem, which
requires further nonperturbative physics.

We use the following conventions and assumptions throughout.
The gauge lattice $\Lambda$ is $E_8\oplus E_8$ or $D_{16}^+$,
even unimodular, with roots of norm squared two. The geometric
orbifold has a crystallographic finite Abelian point group
$H\subset SU(3)$ with no common fixed internal direction.
We use the conventional sixteen-dimensional Cartan of the
heterotic string, commuting gauge shifts (no gauge lattice
rotations), compatible discrete Wilson lines, the usual
supersymmetric GSO and space-group projection, and no additional
projection or discrete torsion phases. The full affine space
group acts consistently on the toroidal CFT. We allow
compatible metric and $B$-field moduli, not blow-up moduli.
The six-dimensional crystallographic classification in
\cite{fischer,olguin} has seventeen Abelian point-group
types under these geometric assumptions.
The assertions concern the full rank-sixteen \emph{perturbative}
gauge Cartan, before anomalous-vector masses or Higgsing.

For a charge $P$ let $h=P^2/2$ in this Euclidean Cartan metric.
We call $\mass\le h$ the weak spectral inequality and
$\mass<h$ the strict one. These names do not identify a
particular physical black-hole extremality function: that
identification uses additional assumptions of the HRR
comparison. In particular enhancement, additional gauge
fields or moduli, masses from the Green--Schwarz mechanism,
loop corrections, and scalar tadpoles can affect the physical
interpretation. No statement is made about nonperturbative
stability or completeness of magnetic objects.

\section{Wilson neutrality and compensation}
Let $W_a$ be the Wilson vectors of the six translations, and set
\[
 M=\Lambda+\sum_a\Z W_a,\qquad
 L=M^\vee=\{P\in\Lambda:P\cdot W_a\in\Z\ \forall a\}.
\]
The dual is taken in the Euclidean gauge space. Since the
Wilson shifts have finite order, $M,L$ are full lattices.
The gauge projection of the parent Narain lattice is $M$:
its gauge coordinate has the form $P_0+\sum_a w^aW_a$.
Equivalently, $L$ is the intersection of this Narain lattice
with the pure gauge subspace. Indeed zero physical internal
left- and right-moving momentum forces winding zero for a
positive definite metric, and at zero winding the momentum
labels obey $n_a=P\cdot W_a$. Thus $L$ is exactly the
set of gauge momenta with zero internal momenta and winding
in the parent toroidal lattice. The assertion is a lattice
identity, not a magnetic identification.

Write the character group of $H$ additively as $\widehat H$.
Let $\chi_i$, $1\le i\le3$, be the three coordinate characters
of the complex geometric representation. Set
\[
 S=\{0,\pm\chi_1,\pm\chi_2,\pm\chi_3\},\qquad
 d(x)=\min\{k\ge0:x\in kS\}.
\]
Faithfulness of the point group implies that $S$ generates
$\widehat H$ (its annihilator is trivial).
For a fixed $P\in L$ and the zero-internal Narain vector let
$\phi(P)$ be its residual phase character under the point
group. More explicitly one can act on the gauge exponential
and internal momentum--winding ground state before applying
the oscillator polarizations. The translation conditions
have already been satisfied; on this one-dimensional
zero-internal ground-state factor the residual action is a
character of $H$ because the full space group acts
consistently. Any affine shift in the geometric action
has no extra momentum phase there. The proof only needs
this character, not a choice of shift representative.

\begin{theorem}[Character-distance bound]\label{thm:dist}
Let $0\ne P\in L$, so $h=P^2/2\in\Z_{>0}$.
There is a conventional GSO and orbifold projected
untwisted one-string state of gauge charge $P$ satisfying
\[
 \mass=h-1+\max\left(0,\left\lceil\frac{d(\phi(P))-h}{2}\right\rceil\right).
\]
In particular $d(\phi(P))\le h$ suffices for a strict
inequality with mass parameter $h-1$, and
$d(\phi(P))\le h+2$ suffices for the weak inequality.
\end{theorem}
\begin{proof}
In light-cone gauge, use a single right-moving transverse
NS fermion of oscillator level $1/2$. The GSO projection
allows this odd fermion excitation. Its possible characters
are the set $S$: the two noncompact transverse directions
are neutral and the complex internal directions have the
stated signs of the twists. The left and right mass formula
with this fermion and zero internal momenta is
\[
 \mass=h+N_L-1=N_R,
\]
where $N_L,N_R$ now count bosonic oscillator levels.
Choose an integer $j\ge0$, put $N_L=j$ and $N_R=h+j-1$.
Use level-one transverse bosons on both sides; each can
supply a character in $S$ and can be repeated. Including
the fermion there are $j+(h+j-1)+1=h+2j$ character slots.
All unused slots can be filled by neutral polarizations.
If $d(\phi(P))\le h+2j$, the sum of their characters can
be $-\phi(P)$, simultaneously canceling every generator.
Bosonic excitations do not change GSO parity. Both sides
satisfy the mass equality and the conventional point group
projection. Taking $j$ minimal gives the stated formula.
The construction uses transverse physical oscillators and
works also for $h=1$; the zero charge needs no statement.
\end{proof}

The theorem gives an attained bound, not a determination
of the lightest state: twisted sectors and nonzero internal
momenta may give better bounds. In particular the one-left
oscillator construction reaches the threshold $h$, not a
strict inequality. This distinction matters for comparing
non-Abelian highest weights.

\section{The seventeen point-group types}
For the nine cyclic types we list the numerator triple of
the twist divided by $N$. For the eight product types the
first generator has numerator $(0,1,-1)$ divided by $N$;
the second has the listed triple divided by $M$. Let
$D=\max_{\widehat H} d$. With the above conventions the
exact values are in Table~\ref{tab:groups}.
They follow by successive sumsets, starting with $0S=\{0\}$;
alternatively express each character as an integral
combination of the three coordinate characters and minimize
the sum of absolute coefficients. The two accompanying
independent standard-library scripts implement these
two methods; the latter exhausts triples of total absolute
value at most four. The classifications give the twist
data \cite[Table~5.2]{fischer} and \cite[Table~1]{olguin}.
\begin{table}[ht]
\centering
\small
\begin{tabular}{lrrl}
\toprule
Point group & Twist numerator & $D$ & Strict for $P^2\ge$ (oscillators)\\
\midrule
$\Z_3$ & $(1,1,-2)$ & 1 & 2\\
$\Z_4$ & $(1,1,-2)$ & 1 & 2\\
$\Z_6$-I & $(1,1,-2)$ & 2 & 4\\
$\Z_6$-II & $(1,2,-3)$ & 1 & 2\\
$\Z_7$ & $(1,2,-3)$ & 1 & 2\\
$\Z_8$-I & $(1,2,-3)$ & 2 & 4\\
$\Z_8$-II & $(1,3,-4)$ & 2 & 4\\
$\Z_{12}$-I & $(1,4,-5)$ & 2 & 4\\
$\Z_{12}$-II & $(1,5,-6)$ & 3 & 6\\
$\Z_2\times\Z_2$ & $(1,0,-1)$ & 1 & 2\\
$\Z_2\times\Z_4$ & $(1,0,-1)$ & 2 & 4\\
$\Z_2\times\Z_6$-I & $(1,0,-1)$ & 3 & 6\\
$\Z_2\times\Z_6$-II & $(1,1,-2)$ & 2 & 4\\
$\Z_3\times\Z_3$ & $(1,0,-1)$ & 2 & 4\\
$\Z_3\times\Z_6$ & $(1,0,-1)$ & 3 & 6\\
$\Z_4\times\Z_4$ & $(1,0,-1)$ & 2 & 4\\
$\Z_6\times\Z_6$ & $(1,0,-1)$ & 4 & 8\\
\bottomrule
\end{tabular}
\caption{Character diameters. The last column is a sufficient bound
from oscillators alone. The last group has an independent strict
construction for every nonzero charge.}\label{tab:groups}
\end{table}

In the five diameter-one cases the original NS vector
polarizations alone cover every residue, so roots in $L$
are massless in the perturbative spectrum (not necessarily
gauge bosons). When $D=2$ or 3 the use of at most one
left boson covers all remaining nonzero sites weakly.
For the last group at $h=1$ there are genuine phases for
which this oscillator construction cannot reach the
threshold. We handle these by different states.

\section{The order-36 case: a short Narain orbit}
For the order-36 group, identify the character group with
$(\Z/6)^2$. Then $S$ contains zero and both signs of
$(1,0)$, $(0,1)$, and $(1,1)$. The sumsets
have sizes $7,19,34,36$ for lengths one through four;
the missing characters at length three are $(2,4)$ and
$(4,2)$.

These phases occur in actual shift data. In $E_8\oplus E_8$
let $a=(1,-1,0^6)$, $b=(3,1,1,1,0^4)$,
$c=(1,0,0,0,3,1,1,0)$ and take generator shift
numerators $A=(a,b)$, $B=(-a,c)$ divided by six.
Both are integral lattice elements; their Gram matrix
has diagonal entries 14 and off-diagonal entry 1,
compared with 2 and 1 for the twist numerators.
The norm congruences hold: for an element $(k,j)$ of
order $o$, the level-matching expression is
$o(k^2+j^2)/3$, an even integer because $6\mid ok,oj$,
since each term equals $(ok/6)2k$ or $(oj/6)2j$. 
The mixed shift congruence is zero.
The root $(a,0)$ has character $(2,4)$.
Thus the missing characters are not an artifact of
enumerating unrealizable abstract characters. This
does not obstruct other string states.

The geometry of this point group is unique in the
classification \cite[Table~C.1]{fischer}, with
the factorized hexagonal lattice $A_2^3$ and pure
rotational generators. The three complex characters
are pairwise distinct even up to conjugation, so
compatible metrics and two-forms split into plane blocks.
Each two-plane has a generator acting by a primitive
60-degree rotation $R$, and $1-R$ is a unimodular integral
matrix (determinant one). Wilson compatibility on the
plane forces $W((1-R)e)=0$ in $\R^{16}/\Lambda$ for
every translation $e$. Thus all discrete Wilson lines are
trivial modulo $\Lambda$. We choose the zero representatives,
so here $L=M=\Lambda$.

\begin{lemma}[Short hexagonal Narain vector]\label{lem:hex}
For every positive metric and constant $B$-field on a
rotation-invariant hexagonal two-torus, there is a nonzero
momentum--winding label with equal left and right
norms at most $2/3$ in the dimensionless convention below.
\end{lemma}
\begin{proof}
In a suitable integral basis write
$G=t\left(\begin{smallmatrix}1&1/2\\1/2&1\end{smallmatrix}\right)$,
$t>0$, $B_{12}=b$, and $T=b+i\sqrt{\det G}$.
Use $n=(d,0), w=(0,c)$, with coprime integers $c,d$.
Then $n\cdot w=0$. The Narain convention
$p_{L,R}=2^{-1/2}e^{-T}(n-Bw\pm Gw)$,
$e^Te=G$, gives
\[
 p_L^2=p_R^2=\frac{|d-cT|^2}{\sqrt3\,\operatorname{Im} T}.
\]
(The sign of $c$ can be changed.)
Choose a bottom row of an integral modular transformation
bringing $T$ to the standard fundamental domain.
The imaginary part there is at least $\sqrt3/2$, so the
fraction is at most $2/3$. This is arithmetic reduction
of a complex number; it does not assume a physical
T-duality of the target orbifold.
\end{proof}
\begin{theorem}\label{thm:36}
For $H=\Z_6\times\Z_6$, every nonzero $P\in L$
admits an untwisted state with $\mass\le h-1/3$.
\end{theorem}
\begin{proof}
Choose the vectors of Lemma~\ref{lem:hex} in the
first two coordinate planes; they have nonzero labels
and their rotation characters detect both generators
jointly. A nontrivial rotation in a plane fixes no
nonzero momentum or winding vector. Hence the combined
label has trivial point-group stabilizer. The orbit
space carries the regular representation (a transitive
free permutation of vector states, possibly with phases,
which can be rephased because the conventional group
action is honest). Choose a neutral GSO-allowed
right-moving spacetime NS polarization and integer
neutral bosons of level $h-1$ on the right, with
$N_L=0$. Equal total left and right internal norms
ensure level matching; the orbit sum projects to an
invariant state even in the presence of the residual
gauge phase. The total left internal norm is at most
$4/3$, giving the result. No gauge charge from winding
is added, since the Wilson representatives are zero.
\end{proof}
\begin{corollary}[Uniform bound]\label{cor:all}
For all seventeen types every nonzero $P\in L$ satisfies
the weak spectral inequality for all compatible toroidal
moduli. It satisfies the strict inequality whenever
$P^2\ge6$. At least six types have a strict bound at
every nonzero $L$ site: the five diameter-one types and
$\Z_6\times\Z_6$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:dist} with Table~\ref{tab:groups}
and Theorem~\ref{thm:36}. In the diameter-one cases
the strict bound is $h-1$. No necessity or optimality
claim for the other small-charge cases is made.
\end{proof}

\section{Primitive twisted sectors of cyclic groups}
We next obtain a separate bound not requiring Wilson
neutrality. In this section the cyclic point group is
generated by $\theta$ of order $N$ with shift $V$ and
twist $v$ from the first nine rows.
Let $k$ be coprime to $N$; we call this a primitive sector.
All three complex directions are rotated by $\theta^k$
and at least one bosonic mode on each side has frequency
$1/N$, as is verified for each triple by modular
multiplication (the conjugate frequencies also occur).
An affine cyclic generator with no invariant directions
can be made a rotation by choosing an origin; the local
gauge shift is then the shift of the corresponding
constructing element.

For every constructing element
$g=(\theta^k,e)$ with translation $e$, write its gauge
shift as $V_g=kV+W(e)$ (modulo $\Lambda$) and assume the
usual local level-matching congruence
$N(V_g^2-(kv)^2)\in2\Z$, with $NV_g\in\Lambda$.
Fixed-point labels are the cosets of translations by
$(1-\theta^k)$ on the lattice. Wilson compatibility
makes the translation homomorphism well-defined on this
quotient, so the local charge cosets collectively exhaust
$kV+M$. There are no invariant internal momenta.
The centralizer of $g$ in the space group consists of
its powers: an element commuting with $g$ has its
translation uniquely determined by its rotation, since
$1-\theta^k$ is invertible; every rotation is represented
by some power of $g$ as $k$ is coprime to $N$.
In the conventional symmetric orbifold, invariance under
the constructing element is the worldsheet translation
condition imposed by level matching: the phase is
$\exp(2\pi i(L_0-\bar L_0))$ on the twisted Hilbert
space with its usual vacuum phase
\cite{giedt,spectra}. Thus there is no separate centralizer
projection in this case. This argument does not extend
without change to nonprimitive powers or general product
point groups.

\begin{theorem}[Primitive-sector bound]\label{thm:prim}
For each of the nine cyclic types and every primitive
$k$, every charge $P\in kV+M$ has a perturbative twisted
state with
\begin{equation}\label{eq:twisted}
 \mass=\max(0,h-1+\delta_k),\qquad
 \delta_k=\frac12\sum_{i=1}^3 f_i(1-f_i),\quad
 f_i=\{kv_i\}.
\end{equation}
For $P\ne0$ this is strictly less than $h$.
\end{theorem}
\begin{proof}
All $0<f_i<1$ and their sum is $a=1$ or 2 by
$\sum v_i=0$. If $a=1$, take an integer NS weight
$r_i=-\lfloor kv_i\rfloor$; if $a=2$ take
$r_i=-\lfloor kv_i\rfloor-1$. Use spacetime component
zero. In the first case $\sum r_i=1$, in the second
$\sum r_i=-1$, so the vector conjugacy class is GSO
allowed. Its shifted components are $f_i$ or $f_i-1$,
respectively. Directly
$(r+kv)^2/2+\delta_k=1/2$ in either case, so the
right mass parameter before adding bosons is zero.
The left mass parameter before bosons is $h-1+\delta_k$.
For a gauge charge $P=P_0+V_g$ with $P_0\in\Lambda$,
the level congruence implies
$N(h-(kv)^2/2)\in\Z$. Also
$N((r+kv)^2/2-(kv)^2/2-1/2)\in\Z$:
$Nr\cdot kv$ is integral, and $(r^2-1)/2$ is integral.
Using the right mass relation gives
$N(h-1+\delta_k)\in\Z$.
Hence the requisite nonnegative bosonic levels
\[
 N_L=\max(0,1-\delta_k-h),\quad
 N_R=\max(0,h-1+\delta_k)
\]
are integral multiples of $1/N$; a frequency $1/N$
boson, repeated arbitrarily, realizes each.
This includes $h<1-\delta_k$ rather than omitting the
small charges. The preceding centralizer argument
and mass matching impose the conventional projection.
Since $0<\delta_k\le3/8<1$, the strict claim follows
when $P\ne0$.
\end{proof}

For orders three and seven all nonidentity powers are
primitive, with $\delta_k=1/3,2/7$ respectively.
Suppose $p\in\{3,7\}$, $pV,pW_a\in\Lambda$,
$pV\cdot W_a,pW_a\cdot W_b\in\Z$, in addition to
the local modular-invariance conditions.
Then $pV\in L$. Let $\Gamma=M+\Z V$ denote the
ambient additive gauge lattice: untwisted charges
lie in $M$ and the twisted ones in its indicated
cosets. Every $M$ charge occurs in some untwisted
state, by choosing its winding and generic momentum
labels with free point-group orbit and matching
the integer left/right levels using the even
Narain pairing. Thus $\Gamma$ is generated by
physical perturbative charges. If $V\in M$, even
the first twisted coset equals $M$, so the whole
lattice is strictly populated by Theorem~\ref{thm:prim}.
Otherwise set $E=L+\Z V$. For $P\in E\setminus L$
the residue belongs to a nonzero coset $kV+M$; for
$L$ use the diameter-one result. Therefore every
nonzero $P\in E$ admits a strict bound. If
$[M:\Lambda]=p^r$, unimodularity gives
$[\Lambda:L]=p^r$ and
\[
 [\Gamma:E]=[M:L]=p^{2r},\qquad
 \Gamma/E\simeq(\Z/p)^{2r}.
\]
Indeed $E\cap M=L$ by the order-$p$ residue of $V$,
and $pM\subset L$ by the congruences.
For example the two-independent-Wilson-line model
of \cite{w24} has $p=3$, $r=2$ and index 81.
This is before its anomalous-vector mass; the physically
projected spectrum has to be addressed separately.
For composite $N$ we assert the strict bounds on primitive
cosets only, not that their union with $L$ is a sublattice.

\paragraph{Non-Abelian interpretation.}
For a dominant weight $\lambda$ of the unbroken
level-one algebra satisfying a strict spectral inequality,
the state can be taken in a representation of highest
weight $\lambda$. In fact at the same mass the weight
$\lambda$ belongs to a representation of highest weight
$\mu\ge\lambda$. If $\mu\ne\lambda$, the difference
is a nonzero sum of simple roots with nonnegative
integral coefficients; because both weights are
dominant and distinct, $\mu^2-\lambda^2>0$.
For completeness, writing $\beta=\mu-\lambda$ gives
$\mu^2-\lambda^2=2\lambda\cdot\beta+\beta^2\ge2$,
using the nonnegative integral root pairings and the
even positive-definite root lattice. Abelian charges
are unchanged. The universal heterotic left mass
lower bound $\alpha'm^2/4\ge\mu^2/2-1$
then rules out strict inequality at $\lambda$.
Here the unbroken algebra is the simply laced
root subalgebra of the level-one gauge lattice,
at compatible moduli without additional enhancements.
No such conclusion is automatic for a merely weak
spectral bound.

\section{Why Wilson neutrality is needed}
A fixed low charge with no Wilson neutrality can fail
the same comparison despite lying in the Wilson-line-free
gauge lattice. We use the six-dimensional $T^4/\Z_3$
example of \cite[Sec.~3.2]{hrr} and \cite[Sec.~4]{rr},
with the shifts in one $E_8$
\[
 V=(1,-1,0^6)/3,\quad W=(0,0,1,1,2,0,0,0)/3
\]
and identical $W$ on both cycles of the first hexagonal
torus. Consider the root
\[P=(0,0,1,0,0,1,0,0).\]
It lies in the gauge lattice, $P\cdot V=0$ and
$P\cdot W=1/3$. The two residues $V,W$ are independent
modulo the gauge lattice, so no nonidentity twisted
sector carries exactly this charge.
Write $s=w_1+w_2$ for the winding sum. The equality
$P=P_0+sW$ forces $3\mid s$.
At $B=0$, the shifted internal covector on that plane
is
\[
 k_i=n_i-P\cdot W+sW^2/2=n_i-1/3+s/3 .
\]
Thus both entries are in $\Z-1/3$.
For $G=t\left(\begin{smallmatrix}1&-1/2\\-1/2&1\end{smallmatrix}\right)$
the minimum of $k^TG^{-1}k$ is $4/(9t)$:
write $k=(a,b)/3$ with $a,b=-1\pmod3$;
$a^2+ab+b^2$ is positive, divisible by three and
attains three. This is an allowed hexagonal Narain
point: under the generating rotation
$R=\left(\begin{smallmatrix}0&-1\\1&-1\end{smallmatrix}\right)$
the shifted covector maps by $R^{-T}$ preserving
its fractional class, while $s$ changes by a
multiple of three. The charge is present, for instance
from a zero-winding nonzero internal momentum orbit.
For every untwisted state with this charge, the
left and right mass formulas and the GSO inequality
give respectively lower bounds $p_L^2/2$ and $p_R^2/2$
since $h=1$. Averaging and using
$p_L^2+p_R^2=k^TG^{-1}k+w^TGw$ on this
plane gives
\[
 \mass\ge\frac{1}{9t}.
\]
For $t<1/9$ it exceeds the spectral comparison
threshold $h=1$. This is a small-radius obstruction
to replacing $L$ by the unshifted gauge lattice in
an all-moduli assertion, within the specified
single-string comparison. It is distinct from the
large-radius examples of \cite{hrr,rr}, and it does
not settle their magnetic mechanism. Other charges
and multiparticle or nonperturbative states are not
classified here.

\section{Discussion}
The contribution is the explicit character-distance
criterion, the exact diameter table with the exceptional
hexagonal remedy, and the strict primitive-sector
formula (including small charges). Broad perturbative
sublattice results, spectral flow and many specific
orbifold examples precede this work \cite{hrr,rr};
the scope of the novelty must be read accordingly.
For prime cyclic groups the enlarged uniform lattice
can provide sharper algebraic inputs to the confined
monopole conjecture of \cite{etheredge,rr}.
The electric proof does not construct a finite-tension
interface between different embeddings, a finite-energy
nonperturbative endpoint or a stable tube. Those physical
questions, as well as the interpretation after rank
reduction and beyond the tree-level mass comparison,
remain open.

\appendix
\section{Reproduction}
The ancillary files \texttt{check\_w17\_paper.py} and
\texttt{audit\_w17\_paper\_independent.py} use only
Python's standard library. The first constructs successive
character sumsets, checks the primitive-sector level and GSO
conditions exactly, and checks the auxiliary arithmetic.
The second exhausts integral triples of coefficients with
total absolute value at most four and separately searches
shifted NS weights. Both must be run without optimization.
They verify the finite data, not by themselves the physical
projection rules or the mathematical geometric arguments.
\end{document}